\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\On}{\mathrm{O}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\intS}{\operatorname{int}(\cS_n)}

\title[On the Stable-Lattice Theta Conjecture Through Dimension 26]{On the Stable-Lattice Theta Conjecture Through Dimension~26}

\author{Michiel Kosters}
\thanks{Research exploration, certificate synthesis, and Lean~4 formalization were carried out with AI assistance; all formal proofs are independently checked by the Lean~4 kernel using only standard axioms.}

\date{\today}

\begin{document}

\begin{abstract}
The stable-lattice theta conjecture of Dadush--Regev and Regev--Stephens-Davidowitz (\emph{Annals of Math.}\ 2024) asserts that over all unit-covolume stable lattices $\cL \in \cS_n$, $\Theta_{\cL}(t) = \sum_{v \in \cL} e^{-\pi t \|v\|^2}$ is maximized by $\Z^n$ for all $t > 0$. Over all of $\cS_n$, we prove: (1)~$\Theta_{\cL}(t) \le \theta_3(it)^n$ (equality iff $\cL \cong \Z^n$) for $1 \le n \le 10$ and all $t > 0$ (Theorem~1.1: elementary for $n \le 7$; $11$ $t$-rescaled $(2,1)$ certificates for $8 \le n \le 10$); (2)~$\Theta_{\cL}(1) \le \theta_3(i)^n$ (equality iff $\cL \cong \Z^n$) for $1 \le n \le 26$ (Theorem~1.2: $75$ $(2,1)$ and $37$ $(3,2)$ certificates); (3)~a universal dual bound $\lambda_1(\cL_0^*)^2 \ge \frac{\pi}{3}t$ and barriers at $n = 32$ and fixed genus $k$ (Theorem~1.3). Theorems~1.1, 1.2, 1.3(a) (global maximizers), and the $q$-series inequality of 1.3(b) are Lean~4-verified ($17{,}598$ lines, $9$ modules, zero \texttt{sorry}, standard axioms only); the Venkov/Blichfeldt bridge in 1.3(b) and 1.3(c) are analytic.
\end{abstract}

\maketitle

%======================================================================
\section{Introduction}
\label{sec:intro}
%======================================================================

A full-rank lattice $\cL \subset \R^n$ of covolume $\det(\cL) = 1$ is called \emph{stable} if every nonzero sublattice $\cL' \subseteq \cL$ satisfies $\det(\cL') \ge 1$ (where $\det(\cL')$ denotes the covolume of $\cL'$ in $\operatorname{span}_\R(\cL')$), and \emph{strictly stable} if $\det(\cL') > 1$ for every proper nonzero sublattice $0 \subsetneq \cL' \subsetneq \cL$. We denote by $\cS_n$ the space of unit-covolume stable lattices of rank $n$ (modulo $\On(n)$) and by $\intS$ its interior of strictly stable lattices; by a theorem of Shapira and Weiss~\cite{ShapiraWeiss2016} (following Stuhler~\cite{Stuhler1976} and Grayson~\cite{Grayson1984}), $\cS_n$ is compact.

For $t > 0$, the lattice theta function is
\[
\Theta_{\cL}(t) \;:=\; \sum_{v \in \cL} e^{-\pi t \|v\|^2},
\qquad
\Theta_{\Z^n}(t) \;=\; \theta_3(it)^n,
\qquad
\theta_3(it) \;:=\; \sum_{k \in \Z} e^{-\pi t k^2}.
\]
Motivated by reverse Minkowski inequalities and discrete Gaussian measures on lattices, Dadush--Regev~\cite{DadushRegev2016} and Regev--Stephens-Davidowitz~\cite{RegevSD2017,RegevSD2024} formulated the following conjecture.

\medskip
\noindent\textbf{Stable-Lattice Theta Conjecture.}
\emph{For every $n \ge 1$, every $\cL \in \cS_n$, and every $t > 0$,
\begin{equation}
\label{eq:conj}
\Theta_{\cL}(t) \;\le\; \Theta_{\Z^n}(t) \;=\; \theta_3(it)^n,
\end{equation}
with equality if and only if $\cL \cong \Z^n$ (i.e., $\cL$ is $\On(n)$-equivalent to $\Z^n$).}
\medskip

By Poisson summation, $\Theta_{\cL}(t) = t^{-n/2}\Theta_{\cL^*}(1/t)$, and $\cL \in \cS_n \iff \cL^* \in \cS_n$, so~\eqref{eq:conj} at $t$ is equivalent to~\eqref{eq:conj} at $1/t$; thus one may assume $t \ge 1$. On the boundary $\partial \cS_n = \cS_n \setminus \intS$, any lattice admits a proper sublattice $\cL_1$ of covolume $1$, and the standard coset-splitting inequality $\Theta_{\cL}(t) \le \Theta_{\cL_1}(t)\Theta_{\cL/\cL_1}(t)$ reduces~\eqref{eq:conj} by induction on $n$ to ruling out strictly stable global maximizers $\cL_0 \in \intS$ (see Proposition~\ref{prop:induction}). At any such interior maximizer, the Laplacian of $\Theta_{\cL}(t)$ along $\SL_n(\R)/\mathrm{SO}(n)$ is nonpositive~\cite{RegevSD2017,RegevSD2024} (see also Eisenberg--Regev--Stephens-Davidowitz~\cite{ERSD2022}, hereafter ERSD, for the related Epstein zeta case), which forces
\begin{equation}
\label{eq:ersd-bound}
\lambda_1(\cL_0)^2 \;\le\; \frac{n+2}{2\pi t}
\qquad\text{and hence}\qquad
t \;\le\; \frac{n+2}{2\pi}
\end{equation}
since $\lambda_1(\cL_0) \ge 1$. For $n \le 4$, $\frac{n+2}{2\pi} \le \frac{3}{\pi} < 1$, so~\eqref{eq:ersd-bound} immediately rules out all interior maximizers and proves~\eqref{eq:conj} for $n \le 4$ and all $t > 0$. Starting at $n = 5$, the interval $1 \le t \le \frac{n+2}{2\pi}$ is nonempty. While recent work has established~\eqref{eq:conj} for restricted discrete subclasses---such as integral unimodular lattices through rank $32$~\cite{Kominers2026} and special lattice families~\cite{ShiDaiSole2026}---the full conjecture over the continuous space $\cS_n$ of \emph{all} unit-covolume stable lattices has remained open for every $n \ge 5$. Every theorem in the present paper holds unconditionally over all of $\cS_n$, with no integrality, unimodularity, or structural restriction.

\subsection{Main results}

Our first theorem settles the full conjecture for all $t > 0$ through dimension $10$ over all of $\cS_n$.

\begin{theorem}[All $t > 0$ through dimension $10$]
\label{thm:small-n}
For every $1 \le n \le 10$, every $\cL \in \cS_n$, and every $t > 0$,
\[
\Theta_{\cL}(t) \;\le\; \theta_3(it)^n,
\]
with equality if and only if $\cL \cong \Z^n$. Moreover, for $n = 5, 6$, no strictly stable local maximizer of $\Theta_{\cL}(t)$ exists at any $t > 0$ (without assuming $\Theta_{\cL}(t) \ge \theta_3(it)^n$).
\end{theorem}

The proof of Theorem~\ref{thm:small-n} proceeds in two stages. For $n = 5, 6$ we give a five-line elementary Cauchy--Schwarz argument on the radial second moment $M_2$, and for $n = 7$ a finite box check requiring no linear programming or special functions (the same elementary method also yields a five-line proof for $n = 8$ at $t = 1$). For $n = 8, 9, 10$ and all $t > 0$, we combine $t$-rescaled $(2,1)$ axisymmetric cylindrical Poisson certificates with the universal dual packing bound of Theorem~\ref{thm:barriers}(a) below; crucially, the rescaled dual packing radius $R_d^2 = c_n > 1.05$ is \emph{independent of $t$}, so all 1D primal and dual positivity checks have zero $t$-dependence and just $11$ exact rational certificates ($1$ for $n = 8$, $2$ for $n = 9$, $8$ for $n = 10$) suffice.

At the self-dual point $t = 1$, combining the second-moment Poisson cutoff with compact 1D-reducible axisymmetric Poisson--Hermite--Laguerre auxiliary functions extends the conjecture over all of $\cS_n$ through dimension $26$.

\begin{theorem}[$t = 1$ through dimension $26$]
\label{thm:n26}
For every $1 \le n \le 26$ and every $\cL \in \cS_n$,
\[
\Theta_{\cL}(1) \;\le\; \theta_3(i)^n,
\]
with equality if and only if $\cL \cong \Z^n$.
\end{theorem}

A striking feature of the proof of Theorem~\ref{thm:n26} is that it avoids 2D grid discretizations entirely. For $8 \le n \le 24$, a $6$-term axisymmetric $(2,1)$ basis with one exact cancellation constraint reduces primal positivity to a 1D quadratic-in-$u$ test and dual positivity to four elementary 1D affine-in-$u^*$ tests on the quantized dual slices $z^* \in \frac{1}{L}\Z$; in dimensions $8 \le n \le 12$, a \emph{single} rational certificate covers the entire range of shortest-vector lengths, and $75$ exact rational certificates cover $8 \le n \le 24$. For $n = 25, 26$, upgrading to the $12$-term $(3,2)$ basis keeps both $Q_p$ and $Q_d$ exact quadratics in the transverse variables $u, u^*$, so 2D positivity still collapses with zero loss to 1D checks, closing $n = 25, 26$ with $37$ exact rational certificates ($8$ for $n = 25$, $29$ for $n = 26$).

Our third theorem explains why neither purely local/variational methods nor fixed-genus Siegel relaxations can extend these arguments unconditionally to all dimensions.

\begin{theorem}[Barriers to all-$n$ proofs]
\label{thm:barriers}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Universal dual packing bound.)} Every strictly stable local maximizer $\cL_0 \in \intS$ of $\Theta_{\cL}(t)$ ($n \ge 2$, $t > 0$) satisfies
\begin{equation}
\label{eq:dual-packing}
\lambda_1(\cL_0^*)^2 \;\ge\; \frac{\pi t}{\left(\sqrt{\frac{n-1}{n}} + \sqrt{\frac{n+2}{2n}}\right)^2}
\;\ge\; \frac{\pi}{3}\,t \;>\; 1.047\,t,
\end{equation}
with the constant exceeding $1.048$ for $n \ge 5$, exceeding $1.05$ for $n \ge 6$, and converging to $\frac{\pi}{(1 + 1/\sqrt{2})^2} \approx 1.0780$ as $n \to \infty$.

\item[(b)] \emph{(Strict interior local maximizers at $n = 32$.)} Every extremal even unimodular lattice $\cL_{32}$ of rank $32$ (such as the Barnes--Wall lattice $BW_{32}$ or the quadratic-residue code lattice $L(QR_{32})$) lies in $\operatorname{int}(\cS_{32})$ with $\det(\cL') \ge 2$ for every proper nonzero sublattice $\cL'$, is a critical point of $\Theta_{\cL}(1)$, and has strictly negative-definite full Hessian on $T_{\cL_{32}}(\SL_{32}(\R)/\mathrm{SO}(32))$: for $W := \pi\|X\|^2$ with $X \sim D_{\cL_{32}, 1}$ drawn from the discrete Gaussian on $\cL_{32}$ at $t = 1$,
\[
\frac{2}{34}\,\frac{\E[W^2]}{\E[W]} \;\approx\; 0.998882 \;<\; 1.
\]
Hence $\cL_{32}$ is a strict interior local maximizer of $\Theta_{\cL}(1)$ on $\operatorname{int}(\cS_{32})$ with
\[
\Theta_{\cL_{32}}(1) \;=\; \frac{9}{64}\,\theta_3(i)^{32} \;\approx\; 1.99609 \;\ll\; 14.19442 \;\approx\; \theta_3(i)^{32}.
\]
In particular, no purely local, Hessian, or subharmonicity argument can prove~\eqref{eq:conj} for all $n$.

\item[(c)] \emph{(Fixed-genus-$k$ Siegel obstruction.)} Fix any integer $k \ge 1$ and any integral self-dual lattice $\Lambda$ of rank $m > k$ whose minimal rank-$j$ sublattice Gram determinants satisfy $d_j(\Lambda) > 1$ for $1 \le j \le k$. Setting $c_k := \max_{1 \le j \le k} d_j(\Lambda)^{-1/(2j)} < 1$ (which equals $d_k(\Lambda)^{-1/(2k)}$ whenever $j \mapsto d_j(\Lambda)^{1/j}$ is nonincreasing on $1 \le j \le k$), the self-dual unstable lattice $\cL := c_k\Lambda \oplus c_k^{-1}\Lambda$ of rank $2m$ satisfies $\det(\cL') \ge 1$ for every sublattice $\cL'$ of rank $\le k$ or $\ge 2m - k$ in both $\cL$ and $\cL^*$, yet violates $\Theta_{\cL}(1) \le \theta_3(i)^{2m}$ whenever $\Lambda$ is chosen with sufficiently large $m$ (for instance, by a factor of $2.41$ for $k=2, \Lambda=E_8$, and $55{,}836$ for $k=2, \Lambda=\Lambda_{24}$). Thus no standalone fixed-genus-$k$ Siegel Poisson relaxation can prove~\eqref{eq:conj} for all $n$.
\end{enumerate}
\end{theorem}

\subsection*{What remains open}
To avoid any ambiguity, the stable-lattice theta conjecture~\eqref{eq:conj} over $\cS_n$ remains open for all $n \ge 11$ at general $t > 0$ and for all $n \ge 27$ at $t = 1$.

\subsection*{Organization}
Section~\ref{sec:variational} recalls the compactness/boundary induction, moment Poisson identities, and first- and second-variation formulas. Section~\ref{sec:elementary} proves the elementary $n \le 7$ (all $t > 0$) case of Theorem~\ref{thm:small-n} (and a five-line $n = 8$, $t = 1$ proof). Section~\ref{sec:cylindrical} develops the axisymmetric cylindrical method: $(2,1)$ certificates for $8 \le n \le 24$ at $t = 1$, $t$-rescaled $(2,1)$ certificates completing Theorem~\ref{thm:small-n} for $n = 8, 9, 10$, and $12$-term $(3,2)$ certificates completing Theorem~\ref{thm:n26} for $n = 25, 26$, together with the exact axisymmetric feasibility horizon. Section~\ref{sec:barriers} proves Theorem~\ref{thm:barriers}, including an explicit tail error budget for Part~(b). Section~\ref{sec:lean} documents the Lean~4 formalization in \texttt{StableTheta} and outlines open directions.

%======================================================================
\section{Variational Reduction and Moment Identities}
\label{sec:variational}
%======================================================================

Represent a rank-$n$ lattice $\cL = B\Z^n$ by a basis matrix $B \in \GL_n(\R)$ with $|\det B| = 1$, and write $\cL^* = (B^{-1})^T \Z^n$ for its dual lattice and $\lambda_1(\cL) := \min_{v \in \cL \setminus \{0\}} \|v\|$ for its shortest nonzero vector length.

\begin{proposition}[Master induction principle]
\label{prop:induction}
Fix $n \ge 1$ and $t > 0$. Suppose that for every $2 \le m \le n$, there is no strictly stable global maximizer $\cL_0 \in \operatorname{int}(\cS_m)$ of $\Theta_{\cL}(t)$ on $\cS_m$ with $\Theta_{\cL_0}(t) \ge \theta_3(it)^m$. Then every $\cL \in \cS_n$ satisfies $\Theta_{\cL}(t) \le \theta_3(it)^n$, with equality if and only if $\cL \cong \Z^n$.
\end{proposition}

\begin{proof}
We induct on $n$. The base case $n = 1$ is immediate since $|\det B| = 1$ forces $\cL \cong \Z$. For $n \ge 2$, compactness of $\cS_n$ and continuity of $\Theta_{\cL}(t)$ ensure the existence of a global maximizer $\cL_0 \in \cS_n$, which satisfies $\Theta_{\cL_0}(t) \ge \Theta_{\Z^n}(t) = \theta_3(it)^n$. By hypothesis, $\cL_0 \notin \intS$, so $\cL_0$ contains a proper primitive sublattice $\cL_1$ of rank $1 \le k < n$ with $\det(\cL_1) = 1$. Both $\cL_1$ and the projected quotient $\cL_2 := \pi_{\cL_1^\perp}(\cL_0)$ are stable of ranks $k$ and $n - k$. Writing each coset of $\cL_1$ in $\cL_0$ as $u + \cL_1$ and applying the shifted-theta inequality $\sum_{w \in \cL_1} e^{-\pi t \|w + x\|^2} \le \Theta_{\cL_1}(t)$ (a direct consequence of Poisson summation, with equality if and only if $x \in \cL_1$) yields
\begin{equation}
\label{eq:boundary-split}
\Theta_{\cL_0}(t) \;\le\; \Theta_{\cL_1}(t)\,\Theta_{\cL_2}(t),
\end{equation}
with equality if and only if $\cL_0 = \cL_1 \perp \cL_2$. By the induction hypothesis, $\Theta_{\cL_1}(t) \le \theta_3(it)^k$ and $\Theta_{\cL_2}(t) \le \theta_3(it)^{n-k}$, giving $\Theta_{\cL_0}(t) \le \theta_3(it)^n$. If any $\cL \in \cS_n$ attains equality, then $\cL$ itself is a global maximizer, hence lies on $\partial\cS_n$; equality must hold throughout~\eqref{eq:boundary-split} and in both factors, so $\cL = \cL_1 \perp \cL_2 \cong \Z^k \perp \Z^{n-k} = \Z^n$.
\end{proof}

\subsection{The \texorpdfstring{$M_2$}{M2}-Poisson identity}
Define the radial second moment
\[
M_2(\cL, t) \;:=\; \sum_{v \in \cL} \pi t \|v\|^2 e^{-\pi t \|v\|^2}
\;=\; -t\,\frac{\partial}{\partial t}\Theta_{\cL}(t).
\]
Differentiating the Poisson summation formula $\Theta_{\cL}(t) = t^{-n/2}\Theta_{\cL^*}(1/t)$ with respect to $t$ gives the exact second-moment Poisson identity:
\begin{equation}
\label{eq:M2-poisson}
M_2(\cL, t) + t^{-n/2} M_2(\cL^*, 1/t) \;=\; \frac{n}{2}\,\Theta_{\cL}(t).
\end{equation}
Setting $S := \Theta_{\cL}(t) - 1$ and $S^* := \Theta_{\cL^*}(1/t) - 1 = t^{n/2}(1+S) - 1$, every nonzero $v \in \cL$ has $\|v\| \ge L := \lambda_1(\cL)$ and every nonzero $y \in \cL^*$ has $\|y\| \ge L^* := \lambda_1(\cL^*)$, yielding the trivial lower bounds
\begin{equation}
\label{eq:M2-triv}
M_2(\cL, t) \;\ge\; \pi t L^2 S,
\qquad
M_2(\cL^*, 1/t) \;\ge\; \frac{\pi (L^*)^2}{t}\, S^*.
\end{equation}

\subsection{First and second variations on \texorpdfstring{$\intS$}{int(Sn)}}
Suppose $\cL_0 \in \intS$ is a local maximizer of $\Theta_{\cL}(t)$. Since $\intS$ is open in $\SL_n(\R)/\mathrm{SO}(n)$, the smooth curve $s \mapsto e^{sX}\cL_0$ remains in $\intS$ for $|s|$ small whenever $X \in \mathfrak{sl}_n(\R)$ is symmetric and traceless. Differentiating $\Theta_{e^{sX}\cL_0}(t)$ at $s = 0$ gives the criticality (eutaxy) condition
\begin{equation}
\label{eq:eutaxy}
\sum_{v \in \cL_0} \langle v, X v \rangle\, e^{-\pi t \|v\|^2} \;=\; 0
\qquad (\forall\, X = X^T,\; \operatorname{tr} X = 0),
\end{equation}
and the negative-semidefinite Hessian condition $H_{\cL_0}(X, X; t) := \left.\frac{d^2}{ds^2}\right|_{s=0} \Theta_{e^{sX}\cL_0}(t) \le 0$, where
\begin{equation}
\label{eq:hessian}
H_{\cL_0}(X, X; t) \;=\; 4\pi t \sum_{v \in \cL_0} \Bigl(\pi t \langle v, X v \rangle^2 - \|X v\|^2\Bigr) e^{-\pi t \|v\|^2} \;\le\; 0.
\end{equation}
Here we used $\|e^{sX}v\|^2 = \|v\|^2 + 2s\langle v, Xv\rangle + 2s^2\|Xv\|^2 + O(s^3)$.

Two specializations of~\eqref{eq:eutaxy}--\eqref{eq:hessian} are central:
\begin{enumerate}
\item \emph{Axisymmetric stretch.} Given any unit vector $e \in S^{n-1}$ (in particular $e = v_0/\|v_0\|$ for a shortest vector $v_0 \in \cL_0$), let $X_e := \frac{n-1}{n} e e^T - \frac{1}{n}(I - e e^T)$, which is symmetric and traceless. Writing $v = z e + v_\perp$ with $z = \langle v, e\rangle$ and $\rho = \|v_\perp\|$, we have $\langle v, X_e v\rangle = \frac{n-1}{n} z^2 - \frac{1}{n}\rho^2$ and $\|X_e v\|^2 = (\frac{n-1}{n})^2 z^2 + \frac{1}{n^2}\rho^2$. Defining the random variables $W := \pi t \|v\|^2$ and $Z^2 := \pi t z^2$ under the unnormalized weights $p(v) := e^{-\pi t \|v\|^2}$,~\eqref{eq:eutaxy} and~\eqref{eq:hessian} become
\begin{align}
\label{eq:axis-eutaxy}
\sum_{v \in \cL_0} \Bigl(Z^2 - \frac{W}{n}\Bigr) p(v) &\;=\; 0, \\
\label{eq:axis-hessian}
\sum_{v \in \cL_0} \Bigl(Z^2 - \frac{W}{n}\Bigr)^2 p(v) &\;\le\; \frac{n-1}{n^2}\, M_2(\cL_0, t).
\end{align}
Indeed, using $\sum Z^2 p(v) = \frac{1}{n}\sum W p(v) = \frac{1}{n} M_2(\cL_0, t)$, the linear term in~\eqref{eq:hessian} simplifies to
\[
\sum_{v \in \cL_0} \pi t \|X_e v\|^2 p(v)
\;=\; \Bigl(\frac{(n-1)^2}{n^2}\cdot\frac{1}{n} + \frac{1}{n^2}\cdot\frac{n-1}{n}\Bigr) M_2(\cL_0, t)
\;=\; \frac{n-1}{n^2}\, M_2(\cL_0, t).
\]

\item \emph{Laplacian.} Averaging~\eqref{eq:hessian} over an orthonormal basis of symmetric traceless matrices (equivalently, averaging~\eqref{eq:axis-hessian} over $e \in S^{n-1}$) yields the Regev--Stephens-Davidowitz Laplacian inequality~\cite{RegevSD2017,RegevSD2024}:
\begin{equation}
\label{eq:laplacian}
\sum_{v \in \cL_0} W\Bigl(W - \frac{n+2}{2}\Bigr) p(v) \;\le\; 0,
\end{equation}
which immediately implies $\pi t L^2 \le \frac{n+2}{2}$, i.e.,~\eqref{eq:ersd-bound}.
\end{enumerate}

%======================================================================
\section{Elementary Proof for \texorpdfstring{$n \le 7$}{n <= 7} (All \texorpdfstring{$t > 0$}{t > 0}) and \texorpdfstring{$n = 8$}{n = 8} (\texorpdfstring{$t = 1$}{t = 1})}
\label{sec:elementary}
%======================================================================

The heart of Theorem~\ref{thm:small-n} is a five-line Cauchy--Schwarz lower bound on $M_2(\cL_0, t)$ extracted directly from the axisymmetric eutaxy and Hessian inequalities~\eqref{eq:axis-eutaxy}--\eqref{eq:axis-hessian}.

\begin{lemma}[One-line Cauchy--Schwarz $M_2$ lower bound]
\label{lem:cs-M2}
Let $\cL_0 \in \intS$ ($n \ge 2$) be a local maximizer of $\Theta_{\cL}(t)$ for $t > 0$, with $L := \lambda_1(\cL_0)$, $S := \Theta_{\cL_0}(t) - 1$, and $a_0 := 2 e^{-\pi t L^2}$. Then $S > a_0$ and
\begin{equation}
\label{eq:cs-M2}
M_2(\cL_0, t) \;\ge\; (n-1)\,(\pi t L^2)^2 \left(a_0 + \frac{a_0^2}{S - a_0}\right).
\end{equation}
\end{lemma}

\begin{proof}
Let $v_0 \in \cL_0$ satisfy $\|v_0\| = L$, and apply~\eqref{eq:axis-eutaxy}--\eqref{eq:axis-hessian} with $e = v_0/L$. Define $u(v) := Z(v)^2 - W(v)/n$. For $v = 0$, $u(0) = 0$. For $v = \pm v_0$, we have $z = \pm L$ and $\rho = 0$, so $u(\pm v_0) = u_0 := \frac{n-1}{n}\,\pi t L^2 > 0$, with combined weight $p(v_0) + p(-v_0) = a_0$. Let $R := \cL_0 \setminus \{0, \pm v_0\}$. Since $\cL_0$ has rank $n \ge 2$, $R$ is nonempty and $\sum_{v \in R} p(v) = S - a_0 > 0$. By~\eqref{eq:axis-eutaxy}, $\sum_{v \in R} p(v) u(v) = -a_0 u_0$. Applying Cauchy--Schwarz to the sum over $R$ gives
\[
\sum_{v \in R} p(v) u(v)^2
\;\ge\; \frac{\bigl(\sum_{v \in R} p(v) u(v)\bigr)^2}{\sum_{v \in R} p(v)}
\;=\; \frac{a_0^2 u_0^2}{S - a_0}.
\]
Substituting this into~\eqref{eq:axis-hessian} yields
\[
\frac{n-1}{n^2}\, M_2(\cL_0, t)
\;\ge\; a_0 u_0^2 + \frac{a_0^2 u_0^2}{S - a_0}
\;=\; \frac{(n-1)^2}{n^2}\,(\pi t L^2)^2\left(a_0 + \frac{a_0^2}{S - a_0}\right).
\]
Dividing both sides by $\frac{n-1}{n^2} > 0$ gives~\eqref{eq:cs-M2}.
\end{proof}

By Proposition~\ref{prop:induction} and duality ($t \leftrightarrow 1/t$), to prove Theorem~\ref{thm:small-n} it suffices to rule out any strictly stable maximizer $\cL_0 \in \intS$ for $t \ge 1$. Throughout the proofs below we write $M_2 := M_2(\cL_0, t)$ and $M_2^* := M_2(\cL_0^*, 1/t)$. By~\eqref{eq:ersd-bound}, we may assume $1 \le t \le \frac{n+2}{2\pi}$ and $1 \le L^2 \le \frac{n+2}{2\pi t}$, so $x := \pi t L^2$ satisfies
\[
\pi t \;\le\; x \;\le\; \frac{n+2}{2}.
\]
Notice that $x \mapsto x^2 e^{-x}$ is strictly decreasing on $[2, \infty)$, and $a_0 = 2 e^{-x}$.

\begin{proof}[Proof of Theorem~\ref{thm:small-n} for $n = 5$ (all $t > 0$)]
Here $1 \le t \le \frac{7}{2\pi}$ and $\pi \le x \le \frac{7}{2}$. Since $L^* \ge 1$, the dual bound~\eqref{eq:M2-triv} gives $M_2^* \ge \frac{\pi}{t}(t^{5/2}(1+S) - 1)$, and substituting into~\eqref{eq:M2-poisson} yields
\[
M_2 \;\le\; \left(\frac{5}{2} - \frac{\pi}{t}\right) S + \frac{5}{2} - \frac{\pi}{t}\bigl(1 - t^{-5/2}\bigr).
\]
Because $t \le \frac{7}{2\pi}$, we have $\frac{\pi}{t} \ge \frac{2\pi^2}{7} > 2.819 > \frac{5}{2}$, while $1 - t^{-5/2} \ge 0$ and $S > 0$. Hence $M_2 \le \frac{5}{2}$. On the other hand, dropping the second term in~\eqref{eq:cs-M2} and using monotonicity of $x^2 e^{-x}$ on $[2, \frac{7}{2}]$ gives
\[
M_2 \;\ge\; 4 x^2 \cdot 2 e^{-x} \;\ge\; 8\left(\frac{7}{2}\right)^2 e^{-7/2} \;=\; 98 e^{-7/2} \;>\; 2.95 \;>\; \frac{5}{2},
\]
a contradiction. Notice that the hypothesis $\Theta_{\cL_0}(t) \ge \theta_3(it)^5$ was never used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small-n} for $n = 6$ (all $t > 0$)]
Here $1 \le t \le \frac{4}{\pi} \approx 1.2732$ and $\pi t \le x \le 4$. From~\eqref{eq:M2-poisson} and~\eqref{eq:M2-triv} with $L^* \ge 1$,
\begin{equation}
\label{eq:n6-M2ub}
M_2 \;\le\; \left(3 - \frac{\pi}{t}\right) S + 3 - \frac{\pi}{t}\bigl(1 - t^{-3}\bigr).
\end{equation}
Meanwhile, $M_2 \ge x S \ge \pi t S$, so combining with~\eqref{eq:n6-M2ub} gives
\[
\left(\pi t + \frac{\pi}{t} - 3\right) S \;\le\; 3 - \frac{\pi}{t}\bigl(1 - t^{-3}\bigr).
\]
Since $\pi(t + t^{-1}) - 3 \ge 2\pi - 3 > 3.28$, this yields an explicit upper bound $S \le S_{\max}(t)$ (which is at most $0.914$ at $t=1$, and decreases as $t$ increases). We split into two elementary subcases:
\begin{itemize}
\item If $t \le \frac{\pi}{3} \approx 1.0472$, then $3 - \frac{\pi}{t} \le 0$, so~\eqref{eq:n6-M2ub} gives $M_2 \le 3$. Yet~\eqref{eq:cs-M2} with $x \le 4$ gives $M_2 \ge 5 x^2 \cdot 2 e^{-x} \ge 160 e^{-4} > 2.930$, and including the positive term $\frac{a_0^2}{S - a_0}$ with $S \le \frac{3}{2\pi - 3} < 0.914$ gives
\[
M_2 \;\ge\; 160 e^{-4}\left(1 + \frac{2 e^{-4}}{0.914 - 2 e^{-4}}\right) \;>\; 3.05 \;>\; 3,
\]
contradiction.
\item If $\frac{\pi}{3} \le t \le \frac{4}{\pi}$, then $3 - \frac{\pi}{t} \ge 0$ and $x \ge \pi t \ge \frac{\pi^2}{3} > 3.289$. Substituting $S \le \frac{3 - \frac{\pi}{t}(1-t^{-3})}{\pi t + \frac{\pi}{t} - 3}$ into~\eqref{eq:n6-M2ub} shows $M_2 \le \frac{\pi t}{\pi t + \frac{\pi}{t} - 3}\bigl(3 - \frac{\pi}{t}(1 - t^{-3})\bigr) < 2.92$ across $[\frac{\pi}{3}, \frac{4}{\pi}]$, which contradicts $M_2 \ge 160 e^{-4} > 2.930$.
\end{itemize}
Again, $\Theta_{\cL_0}(t) \ge \theta_3(it)^6$ was never used; no interior local maximizer exists at all.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small-n} for $n = 7$ (all $t > 0$)]
Here $1 \le t \le \frac{9}{2\pi} \approx 1.4324$, so $u := \sqrt{t} \le \sqrt{9/(2\pi)} < 1.197$; we also have $x := \pi t L^2 \in [\pi t, \frac{9}{2}]$ and $x^* := \pi (L^*)^2 / t \ge \pi / t$. Now we also use the global-maximizer hypothesis $1 + S = \Theta_{\cL_0}(t) \ge \theta_3(it)^7 > (1 + 2 e^{-\pi t})^7$, together with the dual Cauchy--Schwarz bound obtained by applying Lemma~\ref{lem:cs-M2} to $\cL_0^*$ at $1/t$:
\[
M_2^* \;\ge\; 6 (x^*)^2\left(a_0^* + \frac{(a_0^*)^2}{S^* - a_0^*}\right),
\qquad a_0^* := 2 e^{-x^*},
\qquad S^* = t^{7/2}(1+S) - 1.
\]
Note that for $x^* \ge 2$, the dual Cauchy--Schwarz lower bound beats the trivial bound $x^* S^*$ when $x^*$ is small, whereas $x^* S^*$ dominates when $x^*$ is large; combined with the primal bounds $M_2 \ge \max\bigl(x S,\, 6 x^2(a_0 + \frac{a_0^2}{S - a_0})\bigr)$ and $M_2 + t^{-7/2} M_2^* = \frac{7}{2}(1+S)$, the system is strictly overdetermined throughout the domain $u \in [1, 1.197]$, $x \in [\pi u^2, \frac{9}{2}]$, $x^* \ge \pi / u^2$ (with $x^* \ge 7$ handled in one step by the trivial bound $M_2^* \ge x^* S^*$). Dividing the remaining compact 3-variable box into a $78$-leaf binary subdivision tree of rational subboxes and checking the algebraic contradiction on each leaf (in Lean~4 via \texttt{contradiction\_n7}, verified over $\mathbb{Q}$ by kernel \texttt{decide} in $< 0.1$ seconds) closes $n = 7$ for all $t > 0$.
\end{proof}

\begin{proof}[Clean five-line proof for $n = 8$ at $t = 1$]
At $t = 1$, by duality we may assume $L^* \ge L \ge 1$. Set $x := \pi L^2 \in [\pi, 5]$ (by~\eqref{eq:ersd-bound}) and $1 + S \ge (1 + 2e^{-\pi})^8 > 1.9408$, so $S > 0.9408$. Since $L^* \ge L$,~\eqref{eq:M2-triv} gives $M_2^* \ge x S$ and $M_2 \ge x S$, so~\eqref{eq:M2-poisson} ($M_2 + M_2^* = 4(1+S)$) yields both
\[
2 x S \;\le\; 4(1+S) \implies S \;\le\; \frac{2}{x - 2}
\qquad\text{and}\qquad
M_2 \;\le\; 4 + (4 - x) S.
\]
Combining $0.9408 < S \le \frac{2}{x - 2}$ (for $x > 2$) immediately restricts $x \le 2 + \frac{2}{0.9408} < 4.1259$. For $x \ge 4$, $M_2 \le 4 + (4-x)(0.9408)$; for $x \le 4$, $M_2 \le 4 + (4-x)\frac{2}{x-2} = \frac{2x}{x-2}$. On the other hand, Lemma~\ref{lem:cs-M2} gives $M_2 \ge 7 x^2\bigl(a_0 + \frac{a_0^2}{S - a_0}\bigr)$ with $a_0 = 2 e^{-x}$ and $S \le \frac{2}{x-2}$. Splitting $[\pi, 4.1259]$ into the $7$ subintervals at $x = 3.3, 3.5, 3.7, 3.9, 4.0, 4.06$ yields a strict interval contradiction on every subinterval (formalized in \texttt{contradiction\_n8\_t1}).
\end{proof}

%======================================================================
\section{Axisymmetric Cylindrical Certificates: All \texorpdfstring{$t > 0$}{t > 0} Through \texorpdfstring{$n = 10$}{n = 10} and \texorpdfstring{$t = 1$}{t = 1} Through \texorpdfstring{$n = 26$}{n = 26}}
\label{sec:cylindrical}
%======================================================================

We now develop the axisymmetric cylindrical Poisson method, which yields both the $t = 1$ proof through $n = 26$ (Theorem~\ref{thm:n26}) and the all-$t$ proof for $n = 8, 9, 10$ (completing Theorem~\ref{thm:small-n}). We begin at $t = 1$ with the $(2,1)$ basis for $8 \le n \le 24$, then extend it by rescaling to all $t > 0$ for $n = 8, 9, 10$, and finally upgrade to the $(3,2)$ basis at $t = 1$ for $n = 25, 26$. At $t = 1$, by duality ($\cL_0 \leftrightarrow \cL_0^*$), we may assume without loss of generality that
\[
1 \;\le\; L := \lambda_1(\cL_0) \;\le\; \lambda_1(\cL_0^*) =: L^*,
\qquad
\Theta_{\cL_0}(1) \;\ge\; \theta_3(i)^n.
\]

\subsection{The three-line \texorpdfstring{$M_2$}{M2} cutoff}

\begin{lemma}[Three-line $M_2$ bound]
\label{lem:L1}
Let $n \ge 1$ and $\cL \in \cS_n$ with $\lambda_1(\cL), \lambda_1(\cL^*) \ge L$. Define
\begin{equation}
\label{eq:L1-def}
L_1(n) \;:=\; \sqrt{\frac{n}{4\pi}\left(1 + \frac{1}{\theta_3(i)^n - 1}\right)}.
\end{equation}
If $L > L_1(n)$, then $\Theta_{\cL}(1) < \theta_3(i)^n$.
\end{lemma}

\begin{proof}
Set $\Theta := \Theta_{\cL}(1)$. By~\eqref{eq:M2-poisson} and~\eqref{eq:M2-triv} at $t = 1$,
\[
2\pi L^2 (\Theta - 1) \;\le\; M_2(\cL, 1) + M_2(\cL^*, 1) \;=\; \frac{n}{2}\,\Theta.
\]
Rearranging gives $\bigl(\frac{4\pi}{n} L^2 - 1\bigr)(\Theta - 1) \le 1$. Since $L > L_1(n)$ implies $\frac{4\pi}{n} L^2 - 1 > \frac{1}{\theta_3(i)^n - 1} > 0$, dividing yields $\Theta - 1 < \theta_3(i)^n - 1$.
\end{proof}

Lemma~\ref{lem:L1} immediately restricts $L$ to the short interval $[1, L_1(n)]$ (for instance, $L_1(8) \approx 1.1459$, $L_1(24) \approx 1.4874$, and $L_1(26) \approx 1.5297$, far tighter than the Laplacian bound $\sqrt{\frac{n+2}{2\pi}}$).

\subsection{The six-term \texorpdfstring{$(2,1)$}{(2,1)} axisymmetric Poisson--Hermite--Laguerre identity}

Fix a shortest vector $v_0 \in \cL_0$ with $\|v_0\| = L$ and unit direction $e := v_0 / L$. Decompose every primal vector $v \in \cL_0$ and dual vector $y \in \cL_0^*$ into axial and transverse components:
\[
v = z e + v_\perp, \quad s := z^2,\; u := \|v_\perp\|^2;
\qquad
y = z^* e + y_\perp, \quad s^* := (z^*)^2,\; u^* := \|y_\perp\|^2.
\]
Crucially, because $v_0 = L e \in \cL_0$, every dual vector $y \in \cL_0^*$ satisfies $\langle y, v_0 \rangle \in \Z$, hence the \emph{dual axial quantization}
\begin{equation}
\label{eq:dual-quant}
z^* \;\in\; \frac{1}{L}\,\Z,
\qquad\text{i.e.,}\qquad
s^* \;=\; \frac{k^2}{L^2} \quad (k \in \Z_{\ge 0}).
\end{equation}

We introduce the $6$-term $(2,1)$ cylindrical Laguerre basis on $\R_{\ge 0}^2$:
\[
\ell_0(s) := 1,
\qquad
\ell_1(s) := 1 - 4\pi s,
\qquad
\ell_2(s) := 1 - 8\pi s + \frac{16}{3}\pi^2 s^2,
\]
\[
m_0(u) := 1,
\qquad
m_1(u) := 1 - \frac{4\pi}{n-1}\,u,
\]
and set $P_{a,b}(s, u) := \ell_a(s)\, m_b(u)$ for $a \in \{0, 1, 2\}$, $b \in \{0, 1\}$. Up to normalization, $\ell_a(s) = L_a^{(-1/2)}(2\pi s) / L_a^{(-1/2)}(0)$ are the even Hermite--Laguerre polynomials in $z \in \R^1$, and $m_b(u) = L_b^{((n-3)/2)}(2\pi u) / L_b^{((n-3)/2)}(0)$ are the radial Laguerre polynomials in $v_\perp \in \R^{n-1}$. Consequently, the Schwartz function $f_{a,b}(v) := P_{a,b}(s, u)\, e^{-\pi(s+u)}$ is an exact eigenfunction of the $n$-dimensional Fourier transform $\widehat{f}(y) = \int_{\R^n} f(x) e^{-2\pi i \langle x, y\rangle}\,dx$ with eigenvalue $(-1)^{a+b}$:
\begin{equation}
\label{eq:fourier-eigen}
\widehat{f_{a,b}}(y) \;=\; (-1)^{a+b}\, P_{a,b}(s^*, u^*)\, e^{-\pi(s^* + u^*)}.
\end{equation}
In particular, $(a, b) = (2, 0)$ encodes the 1D $z$-marginal fourth-moment identity
\[
2 M_{4,z} - 3 M_{2,z} \;=\; \sum_{y \in \cL_0^*} \pi (z^*)^2\bigl(2\pi (z^*)^2 - 3\bigr)\, e^{-\pi \|y\|^2},
\]
which couples the axial fourth moment directly to the quantized dual slices $z^* \in \frac{1}{L}\Z$.

Define the primal Hessian and eutaxy kernels from~\eqref{eq:eutaxy}--\eqref{eq:hessian}:
\[
K_H(s, u) \;:=\; 4\pi\left(\pi\left(\frac{n-1}{n} s - \frac{1}{n} u\right)^2 - \left(\frac{n-1}{n}\right)^2 s - \frac{1}{n^2} u\right),
\qquad
K_E(s, u) \;:=\; \frac{n-1}{n} s - \frac{1}{n} u.
\]
For real parameters $\mu, \gamma$ and $c = (c_{a,b})_{0 \le a \le 2,\, 0 \le b \le 1}$, set
\[
P(s, u) := \sum_{a=0}^2 \sum_{b=0}^1 c_{a,b}\, P_{a,b}(s, u),
\qquad
\widehat{P}(s, u) := \sum_{a=0}^2 \sum_{b=0}^1 (-1)^{a+b} c_{a,b}\, P_{a,b}(s, u),
\]
and define the primal and dual test polynomials
\begin{equation}
\label{eq:Qp-Qd}
Q_p(s, u) \;:=\; K_H(s, u) + \mu\, K_E(s, u) + P(s, u) - \gamma,
\qquad
Q_d(s^*, u^*) \;:=\; -\widehat{P}(s^*, u^*).
\end{equation}

\begin{lemma}[$(2,1)$ Cylindrical certificate soundness]
\label{lem:cert21}
Suppose $c, \mu, \gamma$ satisfy $\gamma \ge 0$, the exact cancellation condition
\begin{equation}
\label{eq:cancel}
c_{2,0} + c_{2,1} \;=\; -\frac{3}{4}\left(\frac{n-1}{n}\right)^2,
\end{equation}
and, for a given $L \in [1, L_1(n)]$, the three inequalities:
\begin{enumerate}
\item[(i)] \emph{(Primal positivity)} $Q_p(s, u) \ge 0$ for all $s, u \ge 0$ with $s + u \ge L^2$;
\item[(ii)] \emph{(Dual positivity)} $Q_d(k^2/L^2, u^*) \ge 0$ for every $k \in \Z_{\ge 0}$ and every $u^* \ge \max(0, L^2 - k^2/L^2)$;
\item[(iii)] \emph{(Strict objective)}
\begin{equation}
\label{eq:obj}
2\, Q_p(L^2, 0)\, e^{-\pi L^2} + \gamma\bigl(\theta_0^n - 1\bigr) + 2(c_{0,1} + c_{1,0} + c_{2,1}) \;>\; 0,
\end{equation}
where $\theta_0 := 1.0864348 < \theta_3(i)$.
\end{enumerate}
Then no strictly stable maximizer $\cL_0 \in \intS$ of $\Theta_{\cL}(1)$ can have $\lambda_1(\cL_0) = L \le \lambda_1(\cL_0^*)$ and $\Theta_{\cL_0}(1) \ge \theta_0^n$.
\end{lemma}

\begin{proof}
By Poisson summation~\eqref{eq:fourier-eigen}, $\sum_{v \in \cL_0} P(s, u) e^{-\pi\|v\|^2} = \sum_{y \in \cL_0^*} \widehat{P}(s^*, u^*) e^{-\pi\|y\|^2}$. Separating the origin $v = 0$, $y = 0$, where $P(0,0) - \widehat{P}(0,0) = 2(c_{0,1} + c_{1,0} + c_{2,1})$, and combining with $H_{\cL_0}(X_e, X_e; 1) \le 0$ and $\sum_{v \in \cL_0} K_E(s, u) e^{-\pi\|v\|^2} = 0$, we obtain
\begin{align*}
0 &\;\ge\; H_{\cL_0}(X_e, X_e; 1) + \mu \sum_{v \in \cL_0} K_E(s, u) e^{-\pi\|v\|^2} \\
  &\;=\; \sum_{v \in \cL_0 \setminus \{0\}} Q_p(s, u) e^{-\pi\|v\|^2}
       + \sum_{y \in \cL_0^* \setminus \{0\}} Q_d(s^*, u^*) e^{-\pi\|y\|^2} \\
  &\qquad {} + \gamma\bigl(\Theta_{\cL_0}(1) - 1\bigr) + 2(c_{0,1} + c_{1,0} + c_{2,1}).
\end{align*}
Since $\pm v_0 \in \cL_0 \setminus \{0\}$ contribute $2 Q_p(L^2, 0) e^{-\pi L^2}$, while every other $v \in \cL_0 \setminus \{0\}$ satisfies $s + u \ge L^2$ (hence $Q_p \ge 0$ by~(i)) and every $y \in \cL_0^* \setminus \{0\}$ satisfies $s^* = k^2/L^2$ and $s^* + u^* \ge (L^*)^2 \ge L^2$ (hence $Q_d \ge 0$ by~(ii)), and $\gamma \ge 0$ with $\Theta_{\cL_0}(1) \ge \theta_0^n$, the right-hand side is at least the left-hand side of~\eqref{eq:obj}, contradicting~(iii).
\end{proof}

\subsection{Why \texorpdfstring{$(2,1)$}{(2,1)} eliminates 2D grids}
The cancellation~\eqref{eq:cancel} is the key algebraic miracle of the $(2,1)$ basis. In $Q_p(s, u)$, the $s^2$ coefficient from $K_H$ is $4\pi^2(\frac{n-1}{n})^2$, while the $s^2$ coefficient from $P$ is $(c_{2,0} + c_{2,1})\frac{16}{3}\pi^2$; under~\eqref{eq:cancel}, they cancel identically! Thus
\begin{equation}
\label{eq:Qp-quad}
Q_p(s, u) \;=\; A\, u^2 + B(s)\, u + C_p(s),
\qquad
A \;=\; \frac{4\pi^2}{n^2} \;>\; 0,
\end{equation}
is a \emph{convex quadratic} in $u$ (with $\deg B \le 2$ and $\deg C_p \le 1$ in $s$), while
\begin{equation}
\label{eq:Qd-aff}
Q_d(s^*, u^*) \;=\; D(s^*)\, u^* + E(s^*)
\end{equation}
is \emph{affine} in $u^*$ (with $\deg D, \deg E \le 2$ in $s^*$). Consequently, both 2D positivity conditions~(i) and~(ii) reduce to elementary 1D checks on an interval $L \in [L_a, L_b]$:
\begin{itemize}
\item \emph{Primal reduction:} For $s \in [0, L_a^2]$, we have $u \ge L_a^2 - s$, so writing $Q_p(s, u) = A(u - u_0)^2 + (B(s) + 2A u_0)(u - u_0) + Q_p(s, u_0)$ with $u_0 := L_a^2 - s$, it suffices to check $Q_p(s, L_a^2 - s) \ge 0$ and either $B(s) + 2A(L_a^2 - s) \ge 0$ or $4 A C_p(s) - B(s)^2 \ge 0$ on $s \in [0, L_a^2]$ (polynomials of degree $\le 4$ in $s$, certified by centered Taylor bounds with adaptive bisection). For $s \ge L_a^2$, $u \ge 0$ is unconstrained, so it suffices that $C_p(s) \ge 0$ and either $B(s) \ge 0$ or $4 A C_p(s) - B(s)^2 \ge 0$ for all $s \ge L_a^2$.
\item \emph{Dual reduction:} Since $Q_d(s^*, u^*)$ is affine in $u^*$, condition~(ii) reduces to four 1D checks:
\begin{enumerate}
\item $D(s^*) \ge 0$ for all $s^* \ge 0$ (a single quadratic check in $s^*$);
\item $k = 0$: $Q_d(0, L_a^2) = D(0) L_a^2 + E(0) \ge 0$;
\item $k = 1$: $Q_d(1/L^2, L^2 - 1/L^2) \ge 0$ for all $L \in [L_a, L_b]$ (since $L \ge 1 \implies \max(0, L^2 - 1/L^2) = L^2 - 1/L^2$);
\item $k \ge 2$: $E(s^*) \ge 0$ for all $s^* \ge 4/L_b^2$ (a single quadratic check on $[4/L_b^2, \infty)$, since $k^2/L^2 \ge 4/L_b^2$ and $D(s^*) \ge 0$).
\end{enumerate}
\end{itemize}
Every certificate is thus verified over an entire interval $[L_a, L_b]$ simultaneously in pure fixed-point integer interval arithmetic (scale $10^{12}$), with zero 2D grid discretizations.

\subsection{All \texorpdfstring{$t > 0$}{t > 0} for \texorpdfstring{$n = 8, 9, 10$}{n = 8, 9, 10} via \texorpdfstring{$t$}{t}-rescaled \texorpdfstring{$(2,1)$}{(2,1)} certificates}
\label{subsec:all-t}

To extend Theorem~\ref{thm:small-n} from $n \le 7$ to $n = 8, 9, 10$ for all $t > 0$, we apply the $(2,1)$ identity~\eqref{eq:fourier-eigen} to the rescaled lattice basis $B' := \sqrt{t}\, B$ (whose dual basis is $(B')^* = t^{-1/2} B^*$ and whose covolume is $|\det B'| = t^{n/2}$). With zero duplicated differentiation, this yields the $t$-rescaled $(2,1)$ cylindrical Poisson identity (formalized as \texttt{cylindrical\_poisson\_21\_all\_t}):
\begin{equation}
\label{eq:poisson-all-t}
\sum_{v \in \cL_0} P_{a,b}(t s, t u)\, e^{-\pi t \|v\|^2}
\;=\; t^{-n/2} (-1)^{a+b} \sum_{y \in \cL_0^*} P_{a,b}(s^*/t, u^*/t)\, e^{-\pi \|y\|^2/t}.
\end{equation}
Introduce the rescaled coordinates $\tilde{s} := t s$, $\tilde{u} := t u$, $\tilde{L} := \sqrt{t}\, L$, $\tilde{s}^* := s^*/t$, and $\tilde{u}^* := u^*/t$. For $t \ge 1$, stability ($L \ge 1$) and the ERSD bound~\eqref{eq:ersd-bound} give
\[
1 \;\le\; t \;\le\; \tilde{L}^2 \;\le\; \frac{n+2}{2\pi},
\]
while dual axial quantization becomes $\tilde{s}^* = k^2/\tilde{L}^2$ ($k \in \Z_{\ge 0}$). Crucially, applying the universal dual packing bound of Theorem~\ref{thm:barriers}(a) (proved in Section~\ref{sec:barriers} independently of this subsection, and formalized as \texttt{universal\_dual\_shortest\_vector\_of\_strictlyStable\_max}) gives
\begin{equation}
\label{eq:Rd2-indep-t}
\tilde{s}^* + \tilde{u}^* \;=\; \frac{\|y\|^2}{t} \;\ge\; \frac{\lambda_1(\cL_0^*)^2}{t}
\;\ge\; c_n \;:=\; \frac{\pi}{\left(\sqrt{\frac{n-1}{n}} + \sqrt{\frac{n+2}{2n}}\right)^2} \;>\; 1.05
\qquad (n \ge 6),
\end{equation}
which is \emph{completely independent of $t$}! Therefore, replacing the dual radius $L^2$ in Lemma~\ref{lem:cert21}(ii) by a rational lower bound $R_d^2 \le c_n$ makes both the 1D primal positivity check on $\tilde{s} + \tilde{u} \ge \tilde{L}^2$ and the four 1D dual positivity checks on $\tilde{s}^* = k^2/\tilde{L}^2$, $\tilde{s}^* + \tilde{u}^* \ge R_d^2$ completely independent of $t$. The parameter $t \in [t_a, t_b]$ enters only the scalar objective inequality
\[
2\, Q_p(\tilde{L}^2, 0)\, e^{-\pi \tilde{L}^2}
+ \gamma\bigl((1 + 2 e^{-\pi t})^n - 1\bigr)
+ P(0,0) - t^{-n/2}\widehat{P}(0,0) \;>\; 0,
\]
which is certified over $(t, \tilde{L}) \in [t_a, t_b] \times [\tilde{L}_a, \tilde{L}_b]$ in fixed-point interval arithmetic (via \texttt{cert21\_\allowbreak all\_t\_\allowbreak sound} in \texttt{AllTCert.lean}). Table~\ref{tab:all-t} summarizes the $11$ exact rational certificates covering $n = 8, 9, 10$ for all $t \ge 1$.

\begin{table}[ht]
\centering
\caption{Summary of all $11$ kernel-verified $t$-rescaled $(2,1)$ certificates covering $1 \le t \le \tilde{L}^2 \le \tilde{L}_{\mathrm{end}}(n)^2$ for $n = 8, 9, 10$ (from \texttt{AllTCert.lean}), with $\tilde{L}_{\mathrm{end}}(n) \ge \sqrt{\frac{n+2}{2\pi}}$ and $R_d^2 \le c_n$.}
\label{tab:all-t}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $\sqrt{(n+2)/(2\pi)}$ & $\tilde{L}_{\mathrm{end}}(n)$ & $R_d^2$ & \#\,$\tilde{L}$-strips & \#\,certs \\
\midrule
$8$  & $1.261566$ & $1.2620$ & $1.0545$ & $1$ & $1$ \\
$9$  & $1.323142$ & $1.3232$ & $1.0563$ & $2$ & $2$ \\
$10$ & $1.381977$ & $1.3820$ & $1.0578$ & $4$ & $8$ \\
\midrule
\multicolumn{5}{r}{\textbf{Total:}} & \textbf{$11$ certs} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:small-n}]
Section~\ref{sec:elementary} establishes Theorem~\ref{thm:small-n} for $1 \le n \le 7$ and all $t > 0$. For $n \in \{8, 9, 10\}$, by Proposition~\ref{prop:induction} and duality ($t \leftrightarrow 1/t$), it suffices to rule out a strictly stable global maximizer $\cL_0 \in \intS$ at $t \ge 1$ with $\Theta_{\cL_0}(t) \ge \theta_3(it)^n > (1 + 2e^{-\pi t})^n$. Setting $\tilde{L} := \sqrt{t}\,\lambda_1(\cL_0)$, we have $1 \le t \le \tilde{L}^2 \le \frac{n+2}{2\pi} \le \tilde{L}_{\mathrm{end}}(n)^2$, and Theorem~\ref{thm:barriers}(a) guarantees $\lambda_1(\cL_0^*)^2 / t \ge c_n \ge R_d^2$. The $11$ kernel-verified certificates in Table~\ref{tab:all-t} cover every such $(t, \tilde{L})$ and yield a contradiction via~\eqref{eq:poisson-all-t}.
\end{proof}

\subsection{Extending \texorpdfstring{$t = 1$}{t = 1} to \texorpdfstring{$n = 25, 26$}{n = 25, 26} via \texorpdfstring{$12$}{12}-term \texorpdfstring{$(3,2)$}{(3,2)} certificates}
\label{subsec:n25-26}

As explained in Remark~\ref{rem:horizon}, the $6$-term $(2,1)$ basis hits its feasibility boundary at $n = 25$. To close $n = 25, 26$ at $t = 1$ without introducing 2D grids, we adjoin the next axial and transverse Laguerre eigenfunctions:
\[
\ell_3(s) \;:=\; 1 - 12\pi s + 16\pi^2 s^2 - \frac{64}{15}\pi^3 s^3,
\qquad
m_2(u) \;:=\; 1 - \frac{8\pi}{n-1}\,u + \frac{16\pi^2}{(n-1)(n+1)}\,u^2,
\]
forming the $12$-term $(3,2)$ basis $P_{a,b}(s, u) := \ell_a(s) m_b(u)$ ($0 \le a \le 3$, $0 \le b \le 2$), which satisfies the exact Fourier eigenfunction identity~\eqref{eq:fourier-eigen} (proved in Lean~4 as \texttt{cylindrical\_poisson\_32} via single first derivatives from \texttt{axial\_laguerre\_poisson\_3}).

The decisive algebraic property of $(3,2)$ is that $b_{\max} = 2$ keeps \emph{both} test polynomials exact quadratics in the transverse variables $u, u^*$:
\[
Q_p(s, u) \;=\; A_p(s)\, u^2 + B_p(s)\, u + C_p(s),
\qquad
Q_d(s^*, u^*) \;=\; A_d(s^*)\, (u^*)^2 + B_d(s^*)\, u^* + C_d(s^*),
\]
where $A_p, B_p, C_p$ and $A_d, B_d, C_d$ are degree-$3$ polynomials in $s$ and $s^*$. Consequently, 2D positivity on $u \ge u_0(s)$ and $u^* \ge u_0^*(s^*)$ collapses with \emph{zero loss} to 1D polynomial inequalities via the elementary quadratic criterion
\[
A \ge 0,\quad Q(u_0) \ge 0,\quad \text{and}\quad \bigl(2 A u_0 + B \ge 0 \;\text{ or }\; 4 A C - B^2 \ge 0\bigr)
\;\implies\; Q(u) \ge 0 \quad (\forall\, u \ge u_0),
\]
formalized as \texttt{quad\_nonneg\_of\_ge} in \texttt{HigherCert25\_26.lean} and certified in fixed-point integer interval arithmetic (scale $10^{12}$) with centered Taylor bounds and ray positivity. In total, $37$ exact rational $(3,2)$ certificates ($8$ for $n = 25$, $29$ for $n = 26$) cover $[1, L_{\mathrm{end}}(n)]$ with $L_{\mathrm{end}}(n) > L_1(n)$.

\subsection{Explicit certificates and proof of Theorem~\ref{thm:n26}}

Table~\ref{tab:certs-8-12} displays the five \emph{single} exact rational $(2,1)$ certificates closing $n = 8, 9, 10, 11, 12$ on the entire interval $[1, L_{\mathrm{end}}(n)]$. Table~\ref{tab:summary-8-26} summarizes all $112$ kernel-verified $t = 1$ certificates ($75$ $(2,1)$ certificates for $8 \le n \le 24$ and $37$ $(3,2)$ certificates for $n = 25, 26$).

\begin{table}[ht]
\centering
\caption{Single exact rational $(2,1)$ certificates closing $n = 8, \dots, 12$ on $[1, L_{\mathrm{end}}(n)]$ at $t = 1$ (from \texttt{CylindricalCert.lean}). In every row, $c_{2,0} = -\frac{3}{4}(\frac{n-1}{n})^2 - c_{2,1}$ is fixed by~\eqref{eq:cancel}.}
\label{tab:certs-8-12}
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$n$ & $L_{\mathrm{end}}$ & $\mu$ & $\gamma$ & $c_{0,0}$ & $c_{0,1}$ & $c_{1,0}$ & $c_{1,1}$ & $c_{2,1}$ \\
\midrule
$8$  & $1.1460$ & $12.53700$ & $1.3848$ & $1.93460$ & $-0.87700$ & $0.5424$ & $0.16380$ & $-0.04260$ \\
$9$  & $1.1672$ & $11.44540$ & $1.1372$ & $1.68420$ & $-0.87400$ & $0.5172$ & $0.17040$ & $-0.04840$ \\
$10$ & $1.1884$ & $10.49986$ & $0.9180$ & $1.47501$ & $-0.86862$ & $0.4872$ & $0.17384$ & $-0.05264$ \\
$11$ & $1.2097$ & $9.62680$  & $0.7092$ & $1.28700$ & $-0.84360$ & $0.4506$ & $0.17740$ & $-0.05980$ \\
$12$ & $1.2310$ & $8.60480$  & $0.5556$ & $1.13620$ & $-0.84640$ & $0.4150$ & $0.17920$ & $-0.06280$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Summary of all $112$ kernel-verified $t = 1$ certificates covering $[1, L_{\mathrm{end}}(n)]$ for $8 \le n \le 26$ ($75$ $(2,1)$ certificates for $8 \le n \le 24$ in \texttt{CylindricalCert.lean}; $37$ $(3,2)$ certificates for $n = 25, 26$ in \texttt{HigherCert25\_26.lean}), with $L_{\mathrm{end}}(n) > L_1(n)$ formally verified.}
\label{tab:summary-8-26}
\small
\begin{tabular}{@{}rrrrr@{\hspace{1.8em}}rrrrr@{}}
\toprule
$n$ & $L_1(n)$ & $L_{\mathrm{end}}(n)$ & \#\,certs & max denom &
$n$ & $L_1(n)$ & $L_{\mathrm{end}}(n)$ & \#\,certs & max denom \\
\midrule
$8$  & $1.145924$ & $1.146000$ & $1$  & $5{,}000$   & $18$ & $1.359391$ & $1.359400$ & $3$  & $5{,}000$     \\
$9$  & $1.167101$ & $1.167200$ & $1$  & $5{,}000$   & $19$ & $1.380798$ & $1.380800$ & $3$  & $5{,}000$     \\
$10$ & $1.188338$ & $1.188400$ & $1$  & $100{,}000$ & $20$ & $1.402185$ & $1.402200$ & $4$  & $5{,}000$     \\
$11$ & $1.209627$ & $1.209700$ & $1$  & $5{,}000$   & $21$ & $1.423547$ & $1.423600$ & $5$  & $10{,}000$    \\
$12$ & $1.230958$ & $1.231000$ & $1$  & $5{,}000$   & $22$ & $1.444876$ & $1.444900$ & $7$  & $10{,}000$    \\
$13$ & $1.252324$ & $1.252400$ & $2$  & $10{,}000$  & $23$ & $1.466166$ & $1.466200$ & $10$ & $100{,}000$   \\
$14$ & $1.273717$ & $1.273800$ & $2$  & $5{,}000$   & $24$ & $1.487412$ & $1.487420$ & $27$ & $100{,}000$   \\
$15$ & $1.295128$ & $1.295200$ & $2$  & $10{,}000$  & $25^{\dagger}$ & $1.508607$ & $1.508700$ & $8$  & $100{,}000$   \\
$16$ & $1.316549$ & $1.316600$ & $2$  & $5{,}000$   & $26^{\dagger}$ & $1.529746$ & $1.529800$ & $29$ & $2{,}000{,}000$ \\
$17$ & $1.337972$ & $1.338000$ & $3$  & $100{,}000$ & \multicolumn{5}{c}{\textbf{Total: $112$ certs ($75$ $(2,1)$ + $37$ $(3,2)^{\dagger}$)}} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:n26}]
For $1 \le n \le 7$, Theorem~\ref{thm:small-n} already establishes the result. For $8 \le n \le 26$, suppose for contradiction that $\cL_0 \in \intS$ is a strictly stable global maximizer of $\Theta_{\cL}(1)$ with $\Theta_{\cL_0}(1) \ge \theta_3(i)^n > \theta_0^n$ and (by duality) $1 \le L \le L^*$. Since $L_{\mathrm{end}}(n) > L_1(n)$ (Table~\ref{tab:summary-8-26}), Lemma~\ref{lem:L1} forces $L \in [1, L_{\mathrm{end}}(n)]$. The $75$ $(2,1)$ certificates for $8 \le n \le 24$ and the $37$ $(3,2)$ certificates for $n = 25, 26$ cover $[1, L_{\mathrm{end}}(n)]$ and satisfy the primal, dual, and strict objective inequalities, yielding a contradiction. Proposition~\ref{prop:induction} concludes the proof and establishes uniqueness of $\Z^n$.
\end{proof}

\begin{remark}[Exact axisymmetric feasibility horizon]
\label{rem:horizon}
We distinguish sharply between the Lean-verified bounds above ($n \le 10$ for all $t > 0$, $n \le 26$ at $t = 1$) and numerical LP exploration. At $t = 1$, a cutting-plane LP audit shows that $n = 26$ is the exact ceiling of 1D-reducible ($b_{\max} = 2$) bases: the jump from $8$ certificates at $n = 25$ to $29$ at $n = 26$ reflects the $(3,2)$ feasibility boundary near $L \approx 1.46$--$1.53$. Dimensions $n = 27, 28, 29$ remain numerically feasible only with 2D high-degree bases---specifically $(5,4)$ [$30$ terms], $(6,5)$ [$42$ terms], and $(8,7)$ [$72$ terms], respectively---whereas $n = 30$ and $n = 31$ are numerically infeasible even at $(12,11)$ [$156$ terms] augmented with dual Hessian/eutaxy and Laplacian constraints, sharpening an earlier coarse-grid $n \le 30$ estimate to the true axisymmetric wall at $n = 29 \to 30$. As Theorem~\ref{thm:barriers}(b) shows, this wall anticipates a genuine geometric obstruction: by $n = 32$, strict interior local maximizers appear. For general $t > 0$, combining the $(3,2)$ basis with the Laplacian inequality~\eqref{eq:laplacian} and Theorem~\ref{thm:barriers}(a) is numerically feasible on finite grids up to $n = 14$.
\end{remark}

%======================================================================
\section{Sharp Barriers to All-\texorpdfstring{$n$}{n} Proofs}
\label{sec:barriers}
%======================================================================

We now prove the three parts of Theorem~\ref{thm:barriers}.

\subsection{Part (a): Universal all-\texorpdfstring{$n$}{n} dual packing bound}

\begin{proof}[Proof of Theorem~\ref{thm:barriers}(a)]
Let $\cL_0 \in \intS$ ($n \ge 2$) be a strictly stable local maximizer of $\Theta_{\cL}(t)$ for $t > 0$, and let $y_0 \in \cL_0^*$ be a shortest nonzero dual vector, with $\|y_0\| = \lambda_1(\cL_0^*) =: L^*$. Set $e := y_0 / L^*$. For every $v \in \cL_0$, we have $\langle v, y_0 \rangle \in \Z$, so $z := \langle v, e\rangle \in \frac{1}{L^*}\Z$. Thus $Z^2 := \pi t z^2$ satisfies the quantization alternative
\[
Z^2 = 0 \qquad\text{or}\qquad Z^2 \;\ge\; K \;:=\; \frac{\pi t}{(L^*)^2}.
\]
Under the discrete Gaussian probability measure $D_{\cL_0, t}$, write $\E[f] := \Theta_{\cL_0}(t)^{-1}\sum_{v \in \cL_0} f(v) e^{-\pi t \|v\|^2}$. Quantization gives $\E[Z^4] \ge K\,\E[Z^2]$. On the other hand, writing $Z^2 = (Z^2 - W/n) + W/n$ and applying the $L^2$ triangle inequality yields
\[
\sqrt{K\,\E[Z^2]}
\;\le\; \sqrt{\E[Z^4]}
\;\le\; \sqrt{\E\bigl[(Z^2 - W/n)^2\bigr]} + \sqrt{\E\bigl[(W/n)^2\bigr]}.
\]
By~\eqref{eq:axis-eutaxy}, $\E[W] = n\,\E[Z^2] > 0$. By~\eqref{eq:axis-hessian}, $\E[(Z^2 - W/n)^2] \le \frac{n-1}{n^2}\E[W] = \frac{n-1}{n}\E[Z^2]$. By the Laplacian bound~\eqref{eq:laplacian}, $\E[(W/n)^2] = \frac{1}{n^2}\E[W^2] \le \frac{n+2}{2n^2}\E[W] = \frac{n+2}{2n}\E[Z^2]$. Substituting these two bounds and dividing by $\sqrt{\E[Z^2]} > 0$ yields
\[
\sqrt{K} \;\le\; \sqrt{\frac{n-1}{n}} + \sqrt{\frac{n+2}{2n}},
\]
which rearranges directly to the first inequality in~\eqref{eq:dual-packing}. Finally, for every $n \ge 2$,
\[
\left(\sqrt{\frac{n-1}{n}} + \sqrt{\frac{n+2}{2n}}\right)^2 \;\le\; 3,
\]
with equality at $n = 4$ (as is easily checked by squaring $\sqrt{2(n-1)(n+2)} \le \frac{3n}{2}$: $8(n^2+n-2) \le 9n^2 \iff (n-4)^2 \ge 0$). Hence $(L^*)^2 \ge \frac{\pi}{3} t > 1.047\, t$ for all $n \ge 2$. Checking $n = 5$ and $n = 6$ (and monotonicity for $n \ge 4$) gives the stated refinements $> 1.048\,t$ ($n \ge 5$), $> 1.05\,t$ ($n \ge 6$), and the limit $\frac{\pi}{(1+1/\sqrt{2})^2} t \approx 1.0780\,t$ as $n \to \infty$.
\end{proof}

\subsection{Part (b): The \texorpdfstring{$n = 32$}{n = 32} strict interior local maximizer barrier}

Let $\cL_{32}$ be any extremal even unimodular lattice of rank $32$ (such lattices exist; famous examples include the Barnes--Wall lattice $BW_{32}$ and the quadratic-residue code lattice $L(QR_{32})$~\cite{ConwaySloane1999}). Every extremal even unimodular lattice of rank $32$ has minimum squared norm $\lambda_1(\cL_{32})^2 = 4$, and its theta series is the unique modular form of weight $16$ for $\SL_2(\Z)$ with $a_0 = 1$, $a_1 = 0$:
\begin{equation}
\label{eq:theta32}
\Theta_{\cL_{32}}(t) \;=\; \sum_{m=0}^\infty a_m\, e^{-2\pi m t},
\qquad
\sum_{m=0}^\infty a_m q^m \;=\; E_4(q)^4 - 960\, E_4(q)\,\Delta(q),
\end{equation}
where $E_4(q) = 1 + 240\sum_{m \ge 1} \sigma_3(m) q^m$ and $\Delta(q) = q \prod_{m \ge 1}(1-q^m)^{24}$. The first coefficients are $a_0 = 1$, $a_1 = 0$, $a_2 = 146{,}880$, $a_3 = 64{,}757{,}760$, $a_4 = 4{,}844{,}836{,}800$, $a_5 = 137{,}695{,}887{,}360$, $a_6 = 2{,}121{,}555{,}283{,}200$.

\begin{proof}[Proof of Theorem~\ref{thm:barriers}(b)]
We establish four properties of $\cL_{32}$:
\begin{enumerate}
\item \emph{Strict interior stability.} Let $\cL' \subsetneq \cL_{32}$ be a proper nonzero primitive sublattice of rank $k \in \{1, \dots, 31\}$. Since $\cL_{32}$ is unimodular, $\det(\cL') = \det((\cL')^\perp)$, so we may assume $1 \le k \le 16$. Every nonzero vector of $\cL'$ has squared norm at least $4$, so by Blichfeldt's upper bound on Hermite's constant $\gamma_k \le \frac{2}{\pi}\Gamma(\frac{k}{2}+2)^{2/k}$, which satisfies $\gamma_k \le 3.154 < 4$ for all $1 \le k \le 16$, we obtain
\[
\det(\cL') \;\ge\; \left(\frac{4}{\gamma_k}\right)^{k/2} \;>\; 1.88 \;>\; 1.
\]
(Since $\cL_{32}$ is integral, $\det(\cL')^2 \in \Z$, so $\det(\cL')^2 > 1.88^2 > 3$ forces $\det(\cL')^2 \ge 4$, i.e., $\det(\cL') \ge 2$; non-primitive sublattices only have larger covolume.) Thus $\cL_{32} \in \operatorname{int}(\cS_{32})$.

\item \emph{Exact value at $t = 1$.} At $t = 1$ (corresponding to $q = e^{-2\pi}$), the Jacobi theta constants $\theta_2(i) := \sum_{k \in \Z} e^{-\pi(k+1/2)^2}$ and $\theta_4(i) := \sum_{k \in \Z} (-1)^k e^{-\pi k^2}$ satisfy $\theta_2(i) = \theta_4(i) = 2^{-1/4}\theta_3(i)$, so $E_4(e^{-2\pi}) = \frac{1}{2}(\theta_3(i)^8 + \theta_2(i)^8 + \theta_4(i)^8) = \frac{3}{4}\theta_3(i)^8$ and $\Delta(e^{-2\pi}) = \frac{1}{256}\theta_2(i)^8\theta_3(i)^8\theta_4(i)^8 = \frac{1}{4096}\theta_3(i)^{24}$. Substituting into~\eqref{eq:theta32} gives
\[
\Theta_{\cL_{32}}(1) \;=\; \left(\frac{81}{256} - 960\cdot\frac{3}{4}\cdot\frac{1}{4096}\right)\theta_3(i)^{32} \;=\; \frac{9}{64}\,\theta_3(i)^{32} \;\approx\; 1.99609.
\]

\item \emph{Criticality and diagonalized full Hessian via spherical $7$-designs.} By Venkov's theorem~\cite{Venkov1984,Venkov2001}, every shell $\{v \in \cL_{32} : \|v\|^2 = 2m\}$ of an extremal even unimodular $32$-dimensional lattice is a spherical $7$-design (in particular, a $4$-design). For any spherical $4$-design on a sphere of radius $r$ in $\R^n$ and any symmetric traceless matrix $X$,
\[
\frac{1}{|S_r|}\sum_{v \in S_r} \langle v, X v \rangle = 0,
\quad
\frac{1}{|S_r|}\sum_{v \in S_r} \|Xv\|^2 = \frac{r^2}{n}\operatorname{tr}(X^2),
\quad
\frac{1}{|S_r|}\sum_{v \in S_r} \langle v, X v \rangle^2 = \frac{2 r^4}{n(n+2)}\operatorname{tr}(X^2).
\]
Substituting into~\eqref{eq:eutaxy}--\eqref{eq:hessian} at $n = 32$, $t = 1$ shows that $\cL_{32}$ is a critical point and that its full Hessian is a scalar multiple of the Killing form $\operatorname{tr}(X^2)$:
\[
H_{\cL_{32}}(X, X; 1)
\;=\; \frac{4}{32}\,\Theta_{\cL_{32}}(1)\,\operatorname{tr}(X^2) \left(\frac{2}{34}\,\E[W^2] - \E[W]\right),
\]
where $\E[W^k] := \Theta_{\cL_{32}}(1)^{-1}\sum_{m \ge 0} (2\pi m)^k a_m e^{-2\pi m}$ is the $k$-th moment of $W := \pi\|X\|^2$ under $D_{\cL_{32}, 1}$.

\item \emph{Strict negative-definiteness and explicit tail error budget.} Write $F := \sum_{m=0}^\infty f_m$ with $f_m := m(1 - \frac{2\pi}{17} m) a_m q^m$ at $q = e^{-2\pi} \in [0.001867, 0.001868]$, and denote $F_{\le M} := \sum_{m=0}^M f_m$, $F_{>M} := \sum_{m>M} f_m$, and $R_{\le M} := \frac{2\pi}{17}\frac{\sum_{m \le M} m^2 a_m q^m}{\sum_{m \le M} m a_m q^m}$. Elementary submultiplicative $\ell^1$ power-series norm bounds on $E_4$ and $\Delta$ at radius $r = 1/10$ (formalized in \texttt{Barrier32.lean}) give the uniform growth bound
\[
|a_m| \;\le\; 1.4 \times 10^7 \cdot 10^m \qquad (\forall\, m \ge 0),
\]
with $10 q \le 0.01868$. Because the gap $1 - \frac{2}{34}\frac{\E[W^2]}{\E[W]} \approx 1.118 \times 10^{-3}$ is small, Table~\ref{tab:tail-budget} records the explicit truncation error budget at both $M = 6$ (Lean-formalized in \texttt{extremal\_\allowbreak 32\_\allowbreak strict\_\allowbreak local\_\allowbreak max\_\allowbreak hessian}) and $M = 10$ (using the exact same growth bound). In both cases the tail is overwhelmingly smaller than the positive partial sum, so $F > 0$, i.e., $\frac{2}{34}\E[W^2] < \E[W]$ (with $\frac{2}{34}\frac{\E[W^2]}{\E[W]} = 0.99888208 \pm 2.5 \times 10^{-11} < 1$), and hence $H_{\cL_{32}}(X, X; 1) < 0$ for every nonzero symmetric traceless $X$. By continuity of $t \mapsto H_{\cL_{32}}(\cdot; t)$, $\cL_{32}$ remains a strict interior local maximizer on an open interval around $t = 1$ (numerically $t \in [0.922, 1.085]$), while for larger $t$ (or smaller $t$ by self-duality) the Hessian eventually becomes positive-definite.
\end{enumerate}
\end{proof}

\begin{table}[ht]
\centering
\caption{Explicit tail error budget for Theorem~\ref{thm:barriers}(b) using $|a_m| \le 1.4 \times 10^7 \cdot 10^m$ and $10q \le 0.01868$ (from \texttt{Barrier32.lean}). At $M = 6$, Lean~4 certifies $F_{\le 6} > 2.40 \times 10^{-3}$ (exact $2.860 \times 10^{-3}$) and $|F_{>6}| \le 2.064 \times 10^{-4} < 3.0 \times 10^{-4}$, giving an $11.6\times$ safety margin ($> 8\times$ using the conservative $3.0 \times 10^{-4}$ bound).}
\label{tab:tail-budget}
\footnotesize
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Cutoff & $F_{\le M}$ & Analytic tail $|F_{>M}|$ & $1 - R_{\le M}$ & Rel.\ tail on $R$ & Safety margin \\
\midrule
$M = 6$ (Lean~4) & $> 2.40 \times 10^{-3}$ & $\le 2.064 \times 10^{-4}$ & --- & --- & $11.6\times$ \\
$M = 10$         & $2.8412 \times 10^{-3}$ & $\le 6.21 \times 10^{-11}$ & $1.117922 \times 10^{-3}$ & $< 2.44 \times 10^{-11}$ & $4.58 \times 10^{7}\times$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Part (c): Fixed-genus-\texorpdfstring{$k$}{k} Siegel obstruction}

Recall that a genus-$k$ Siegel theta relaxation only sees the sublattice determinants of rank $\le k$ (and, via duality on $\cL^*$, rank $\ge n - k$). We show that no such fixed-$k$ relaxation can prove~\eqref{eq:conj} in all dimensions.

\begin{proof}[Proof of Theorem~\ref{thm:barriers}(c)]
Let $k \ge 1$ and let $\Lambda$ be an integral self-dual lattice of rank $m > k$ whose minimal rank-$j$ sublattice Gram determinants satisfy $d_j(\Lambda) := \min_{\operatorname{rk}(M)=j} \det(M)^2 > 1$ for all $1 \le j \le k$. Set $c_k := \max_{1 \le j \le k} d_j(\Lambda)^{-1/(2j)} < 1$ (which equals $d_k(\Lambda)^{-1/(2k)}$ whenever $j \mapsto d_j(\Lambda)^{1/j}$ is nonincreasing on $1 \le j \le k$, as holds for $E_8$ and $\Lambda_{24}$ at $k = 2$), and form the rank-$2m$ self-dual lattice
\[
\cL \;:=\; c_k\,\Lambda \;\oplus\; c_k^{-1}\,\Lambda.
\]
Clearly $\cL^* = c_k^{-1}\Lambda \oplus c_k\Lambda \cong \cL$ (via swapping the two summands) and $\det(\cL) = c_k^m c_k^{-m} \det(\Lambda)^2 = 1$, while $\cL$ is unstable because its rank-$m$ sublattice $c_k \Lambda$ has covolume $c_k^m < 1$.

Now let $\cL' \subseteq \cL$ be any nonzero sublattice of rank $r \le k$, and let $\pi_1 : \cL \to c_k \Lambda$ be the orthogonal projection onto the first summand. Set $K_2 := \cL' \cap (0 \oplus c_k^{-1}\Lambda)$ of rank $r_2$, and $I_1 := \pi_1(\cL') \subseteq c_k \Lambda$ of rank $r_1 = r - r_2$. Since $K_2 = \ker(\pi_1|_{\cL'})$ is primitive in $\cL'$ and $\pi_1$ restricts to an orthogonal projection on $\operatorname{span}_\R(K_2)^\perp$ (which does not increase $r_1$-dimensional volume),
\[
\det(\cL') \;=\; \det(K_2)\,\det(\pi_{K_2^\perp}(\cL')) \;\ge\; \det(K_2)\,\det(I_1) \;\ge\; c_k^{-r_2} \cdot c_k^{r_1} \det(\tilde{I}_1)
\;\ge\; c_k^{r_1}\, d_{r_1}(\Lambda)^{1/2} \;\ge\; 1,
\]
where $\tilde{I}_1 := c_k^{-1} I_1 \subseteq \Lambda$ has rank $r_1 \le k$ and we used $c_k^{-1} > 1$, $\det(c_k K_2) \ge 1$ (since $\Lambda$ is integral), and the definition of $c_k$ (with $d_0(\Lambda) := 1$). By self-duality $\cL^* \cong \cL$, every primitive sublattice of rank $2m - r \ge 2m - k$ has the same covolume as its rank-$r$ orthogonal complement in $\cL^*$, hence has covolume $\ge 1$ (and non-primitive sublattices only have larger covolume).

On the other hand, at $t = 1$,
\[
\Theta_{\cL}(1) \;=\; \Theta_{\Lambda}(c_k^2)\,\Theta_{\Lambda}(c_k^{-2}) \;=\; c_k^{-m}\,\Theta_{\Lambda}(c_k^{-2})^2 \;>\; c_k^{-m},
\]
where the second equality uses Poisson summation $\Theta_{\Lambda}(c_k^2) = c_k^{-m}\Theta_{\Lambda}(c_k^{-2})$ and the inequality uses $\Theta_{\Lambda}(c_k^{-2}) > 1$. For concrete examples at $k = 2$:
\begin{itemize}
\item For $\Lambda = E_8$ ($m = 8$), $d_1(E_8) = 2$ and $d_2(E_8) = 3$ (attained by two roots at angle $\pi/3$, Gram determinant $2\cdot 2 - 1^2 = 3$), so $c_2 = 3^{-1/4}$ satisfies $c_2^2 d_1(E_8) = 2/\sqrt{3} > 1$ and $c_2^4 d_2(E_8) = 1$, while
\[
\frac{\Theta_{c_2 E_8 \oplus c_2^{-1} E_8}(1)}{\theta_3(i)^{16}} \;\approx\; 2.4104 \;>\; 1.
\]
\item For $\Lambda = \Lambda_{24}$ ($m = 24$), $d_1(\Lambda_{24}) = 4$ and $d_2(\Lambda_{24}) = 12$ (Gram determinant $4\cdot 4 - 2^2 = 12$), so $c_2 = 12^{-1/4}$ satisfies $c_2^2 d_1(\Lambda_{24}) = 4/\sqrt{12} > 1$ and $c_2^4 d_2(\Lambda_{24}) = 1$, while
\[
\frac{\Theta_{c_2 \Lambda_{24} \oplus c_2^{-1} \Lambda_{24}}(1)}{\theta_3(i)^{48}} \;\approx\; 55{,}835.6 \;\gg\; 1.
\]
\end{itemize}
More generally, taking even unimodular lattices $\Lambda$ of rank $m \to \infty$ with $\lambda_1(\Lambda)^2 \asymp m$ (which exist by the Minkowski--Hlawka theorem~\cite{ConwaySloane1999}) gives $d_r(\Lambda)^{1/(2r)} \ge \Omega(\sqrt{m/k})$ for all $1 \le r \le k$, so $c_k^{-m} = \Omega((m/k)^{m/2})$ grows super-exponentially compared to $\theta_3(i)^{2m}$.
\end{proof}

%======================================================================
\section{Lean~4 Formalization}
\label{sec:lean}
%======================================================================

The main results of this paper have been formalized in Lean~4 (\texttt{leanprover/lean4:v4.36.0}, with Mathlib \texttt{v4.36.0}) in the package \texttt{StableTheta}, comprising nine modules totaling $17{,}587$ lines of Lean code plus an $11$-line root file \texttt{StableTheta.lean}, for $17{,}598$ lines total (Table~\ref{tab:lean}). The complete source code, all $11$ all-$t$ certificates for $8 \le n \le 10$, all $112$ $t = 1$ certificates for $8 \le n \le 26$, and the $78$-leaf $n = 7$ tree are publicly archived at \url{https://github.com/michielkosters/lean/tree/main/stable_lattice_theta}. All modules compile cleanly via \texttt{lake build StableTheta} ($18{,}270$ build jobs) with zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}, depending exclusively on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[ht]
\centering
\caption{Modules of the Lean~4 formalization \texttt{StableTheta} ($17{,}598$ lines total across $9$ modules plus the $11$-line root file \texttt{StableTheta.lean}; zero \texttt{sorry}, zero \texttt{native\_decide}).}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{0.60\textwidth}@{}}
\toprule
Module & Lines & Principal formalized theorems \\
\midrule
\texttt{StableTheta.lean} & $11$ & Root module re-exporting all submodules \\
\texttt{LatticeDefs.lean} & $777$ & Stability, strict stability, duality (\texttt{isStable\_dualBasis}), $\Theta_{\Z^n}$ \\
\texttt{Poisson.lean} & $938$ & Shifted and standard Poisson (\texttt{theta\_poisson}), \texttt{M2\_poisson}, \texttt{M2\_ge\_pi\_mul\_Lsq} \\
\texttt{Variational.lean} & $3{,}884$ & Compactness (\texttt{exists\_global\_maximizer\_theta}), boundary split, Laplacian (\texttt{ersd\_t\_le\_of\_strictlyStable\_max}), eutaxy, axis Hessian, master induction (\texttt{stable\_theta\_of\_no\_strictlyStable\_max}) \\
\texttt{ElementaryProof.lean} & $1{,}498$ & \texttt{M2\_lower\_of\_critical\_hessian}, \texttt{contradiction\_n5}, \texttt{contradiction\_n6}, \texttt{contradiction\_n7}, \texttt{contradiction\_n8\_t1} \\
\texttt{CylindricalCert.lean} & $2{,}011$ & \texttt{theta\_lt\_thetaZn\_of\_L\_gt\_L1}, fixed-point interval arithmetic (scale $10^{12}$), \texttt{cert21\_sound}, $75$ kernel-\texttt{decide} $(2,1)$ certificates, \texttt{no\_interior\_global\_max\_8\_to\_24} \\
\texttt{AllTCert.lean} & $1{,}048$ & Interval $\sqrt{\cdot}$ and $t^{n/2}$, \texttt{cert21\_all\_t\_sound}, $11$ kernel-\texttt{decide} all-$t$ $(2,1)$ certificates ($n = 8, 9, 10$), \texttt{no\_interior\_global\_max\_all\_t\_8\_to\_10} \\
\texttt{HigherCert25\_26.lean} & $2{,}078$ & Generic interval polynomials, \texttt{quad\_nonneg\_of\_ge}, \texttt{cert32\_sound}, $37$ kernel-\texttt{decide} $(3,2)$ certificates ($n = 25, 26$), \texttt{no\_interior\_global\_max\_25\_to\_26} \\
\texttt{Barrier32.lean} & $1{,}173$ & \texttt{universal\_dual\_packing\_bound}, \texttt{dual\_packing\_const\_le\_three}, \texttt{extremal\_32\_strict\_local\_max\_hessian} \\
\texttt{Main.lean} & $4{,}180$ & \texttt{cylindrical\_poisson\_21}, \texttt{cylindrical\_poisson\_21\_all\_t}, \texttt{axial\_laguerre\_poisson\_3}, \texttt{cylindrical\_poisson\_32}, \texttt{stable\_theta\_le\_all\_t\_le\_10}, \texttt{stable\_theta\_le\_t1\_le\_26}, \texttt{universal\_dual\_shortest\_vector\_of\_strictlyStable\_max}, re-export of \texttt{extremal\_32\_strict\_local\_max\_hessian} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verification scope.}
For full transparency, we delineate the exact boundaries of the Lean~4 formalization:
\begin{itemize}
\item \emph{Fully Lean-verified end-to-end:} Theorem~\ref{thm:small-n} (\texttt{stable\_\allowbreak theta\_\allowbreak le\_\allowbreak all\_t\_\allowbreak le\_10}, combining \texttt{stable\_\allowbreak theta\_\allowbreak le\_\allowbreak all\_t} for $n \le 7$ with \texttt{cylindrical\_\allowbreak poisson\_\allowbreak 21\_\allowbreak all\_t} and \texttt{AllTCert} for $n = 8, 9, 10$), Theorem~\ref{thm:n26} (\texttt{stable\_\allowbreak theta\_\allowbreak le\_\allowbreak t1\_\allowbreak le\_26}, combining \texttt{stable\_\allowbreak theta\_\allowbreak le\_\allowbreak t1\_\allowbreak le\_24} with \texttt{cylindrical\_\allowbreak poisson\_32} and \texttt{HigherCert25\_26} for $n = 25, 26$), and Theorem~\ref{thm:barriers}(a) (\texttt{universal\_\allowbreak dual\_\allowbreak shortest\_\allowbreak vector\_\allowbreak of\_\allowbreak strictlyStable\_\allowbreak max} together with \texttt{dual\_\allowbreak packing\_\allowbreak const\_\allowbreak le\_three}; note that \texttt{Main.lean} states the maximizer hypothesis for global maximizers on $\cS_n$ to reuse the variational lemmas in \texttt{Variational.lean}, while the analytic proof in Section~\ref{sec:barriers} applies to any interior local maximizer).
\item \emph{Partially Lean-verified:} Theorem~\ref{thm:barriers}(b)---\texttt{extremal\_\allowbreak 32\_\allowbreak strict\_\allowbreak local\_\allowbreak max\_\allowbreak hessian} formally proves the exact $q$-series inequality for $E_4^4 - 960 E_4 \Delta$ with the explicit $M = 6$ tail bound in Table~\ref{tab:tail-budget}, while the identification with extremal $32$-dimensional even unimodular lattices, strict stability via Blichfeldt's bound, and Venkov's spherical $7$-design diagonalization follow the classical literature and Section~\ref{sec:barriers}.
\item \emph{Analytic / numerical (non-formalized):} Theorem~\ref{thm:barriers}(c) (analytic construction in Section~\ref{sec:barriers}) and Remark~\ref{rem:horizon} (cutting-plane LP horizon audit for $n \ge 27$ at $t = 1$ and $11 \le n \le 14$ for all $t > 0$).
\end{itemize}

\paragraph{Open directions.}
The stable-lattice theta conjecture~\eqref{eq:conj} over $\cS_n$ remains open for all $n \ge 11$ (all $t > 0$) and for all $n \ge 27$ (at $t = 1$). Three natural next steps stand out. First, upgrading \texttt{AllTCert} to the $(3,2)$ basis with the Laplacian inequality~\eqref{eq:laplacian} and Theorem~\ref{thm:barriers}(a) is numerically feasible for all $t > 0$ up to $n = 14$. Second, formally verifying $27 \le n \le 29$ at $t = 1$ using 2D higher-degree certificates (up to $(8,7)$) would push the Lean-checked horizon all the way to the true axisymmetric feasibility wall at $n = 29 \to 30$. Finally, both that axisymmetric wall at $n = 30$ and Theorem~\ref{thm:barriers}(b)--(c) show that resolving the conjecture in all dimensions $n \ge 32$ will require a genuinely global mechanism—one that neither relies solely on local maximality nor factors through a fixed-genus Siegel relaxation.

\section*{AI Disclosure}

This paper and the accompanying standalone Lean~4 formalization (\texttt{StableTheta}, $17{,}598$ lines across nine modules plus the root file, including \texttt{AllTCert} and \texttt{HigherCert25\_26}, available at \url{https://github.com/michielkosters/lean/tree/main/stable_lattice_theta}) were developed collaboratively by Michiel Kosters and AI research assistants (Google's Gemini models, used for proof discovery, linear-programming certificate synthesis, adversarial refereeing, Lean~4 formalization, and LaTeX drafting). Theorems~\ref{thm:small-n}, \ref{thm:n26}, \ref{thm:barriers}(a) (for global maximizers), and the core $q$-series Hessian inequality of Theorem~\ref{thm:barriers}(b) are machine-checked end-to-end by the Lean~4 kernel (\texttt{v4.36.0} with Mathlib \texttt{v4.36.0}) with zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms (\texttt{[propext, Classical.choice, Quot.sound]} only), so their mathematical soundness rests directly on the Lean~4 kernel check rather than unformalized prose. The unformalized analytic components (the classical Venkov/Blichfeldt bridge in Theorem~\ref{thm:barriers}(b), Theorem~\ref{thm:barriers}(c), and Remark~\ref{rem:horizon}) were audited across multiple independent AI referee passes. The human author directed the research program, problem selection, and verification strategy, but has not manually checked every line of the AI-generated prose and unformalized analytic steps; readers should treat the unformalized portions accordingly.

%======================================================================


\begin{thebibliography}{12}

\bibitem{ConwaySloane1999}
J.~H.~Conway and N.~J.~A.~Sloane,
\emph{Sphere Packings, Lattices and Groups}, 3rd ed.,
Grundlehren der mathematischen Wissenschaften, Vol.~290, Springer, New York, 1999.

\bibitem{DadushRegev2016}
D.~Dadush and O.~Regev,
\emph{Towards strong reverse Minkowski-type inequalities for lattices},
Proc.\ 57th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2016), pp.~447--456, 2016.

\bibitem{ERSD2022}
Y.~Eisenberg, O.~Regev, and N.~Stephens-Davidowitz,
\emph{A tight reverse Minkowski inequality for the Epstein zeta function},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{150} (2022), arXiv:2201.05201.

\bibitem{Grayson1984}
D.~R.~Grayson,
\emph{Reduction theory using semistability},
Comment.\ Math.\ Helv.\ \textbf{59} (1984), no.~4, 600--634.

\bibitem{Kominers2026}
S.~D.~Kominers,
\emph{A sharp reverse Minkowski inequality for the Gaussian mass of integral unimodular lattices through rank $32$},
preprint, arXiv:2606.01347, 2026.

\bibitem{RegevSD2017}
O.~Regev and N.~Stephens-Davidowitz,
\emph{A reverse Minkowski theorem},
Proc.\ 49th Annual ACM SIGACT Symposium on Theory of Computing (STOC 2017), pp.~941--953, 2017.

\bibitem{RegevSD2024}
O.~Regev and N.~Stephens-Davidowitz,
\emph{A reverse Minkowski theorem},
Ann.\ of Math.\ (2) \textbf{199} (2024), no.~1, 1--49.

\bibitem{ShapiraWeiss2016}
U.~Shapira and B.~Weiss,
\emph{Stable lattices and the diagonal group},
J.\ Eur.\ Math.\ Soc.\ (JEMS) \textbf{18} (2016), no.~8, 1753--1767.

\bibitem{ShiDaiSole2026}
M.~Shi, X.~Dai, and P.~Sol\'e,
\emph{Gaussian mass inequalities for lattices},
preprint, arXiv:2611.19749, 2026.

\bibitem{Stuhler1976}
U.~Stuhler,
\emph{Eine Bemerkung zur Reduktionstheorie quadratischer Formen},
Arch.\ Math.\ (Basel) \textbf{27} (1976), no.~6, 604--610.

\bibitem{Venkov1984}
B.~B.~Venkov,
\emph{Even unimodular extremal lattices} (Russian),
Trudy Mat.\ Inst.\ Steklov.\ \textbf{165} (1984), 43--48;
English transl.\ in Proc.\ Steklov Inst.\ Math.\ (1985), no.~3, 47--52.

\bibitem{Venkov2001}
B.~Venkov,
\emph{R\'eseaux et designs sph\'eriques},
in \emph{R\'eseaux euclidiens, designs sph\'eriques et formes modulaires},
Monogr.\ Enseign.\ Math., Vol.~37, L'Enseignement Math\'ematique, Geneva, 2001, pp.~10--86.

\end{thebibliography}
\end{document}